\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}{Claim}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\title{Local Certification of 2-Connectivity:\\ Vertex and Edge Versions Differ}
\hypersetup{pdftitle={Local Certification of 2-Connectivity: Vertex and Edge Versions Differ},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In a local certification scheme every vertex of a connected graph gets a label, looks at the labels and identifiers of its neighbours, and accepts or rejects. All vertices accept some labelling if the graph has the property, and no labelling otherwise. The size of the scheme is the largest number of bits of a label. For graphs with $n$ vertices we prove the following.
\begin{itemize}
\item Every scheme for 2-vertex-connectivity has size at least $\frac14\log_2 n-O(1)$, even on planar graphs of pathwidth at most $3$. With the known upper bound the optimal size is $\Theta(\log n)$. The bound for connected graphs is verified in Lean~4.
\item 2-edge-connectivity has a scheme of size $O(\log\log n)$ that uses no identifiers. Without identifiers and without knowledge of $n$ this is optimal up to a constant factor.
\item The labels of this scheme have $O(\log(D+1))$ bits on graphs of degeneracy at most $D$.
\end{itemize}
\end{abstract}

\section{Introduction}

In a \emph{local certification scheme} for a graph property, a prover gives every vertex a label. Then every vertex looks at its own identifier and label and at the identifiers and labels of its neighbours, and accepts or rejects. If the graph has the property, some labelling makes all vertices accept. If it does not, every labelling makes some vertex reject. The \emph{size} of the scheme is the largest number of bits of a label. Graphs are connected and have $n$ vertices, with distinct identifiers from $\{1,\dots,n^c\}$ for a constant $c\ge1$.

For $k$-connectivity with constant $k\ge3$ the size is known to be at least of order $\log n$, and for $k$-edge-connectivity it is of that order~\cite{cert}. Whether $k$-vertex-connectivity needs $\Omega(\log n)$ bits for every $k\ge2$ is Open Question~57 in~\cite{decomp}, and the case $k=2$ is left open in~\cite{cert}. Theorem~\ref{thm:lb} settles this case. Theorems~\ref{thm:ub} and~\ref{thm:anon} show that 2-edge-connectivity behaves differently.

\subsection*{Results}

\begin{theorem}\label{thm:lb}
Every scheme for 2-vertex-connectivity has size at least $\frac14\log_2 n-O(1)$. This holds even if the identifiers are exactly $1,\dots,n$, the verifier knows $n$, and the graphs are promised to be planar and of pathwidth at most $3$.
\end{theorem}

\begin{theorem}\label{thm:ub}
There is a scheme of size $O(\log\log n)$ for 2-edge-connectivity. It does not use identifiers, and the verifier does not need to know $n$.
\end{theorem}

\begin{theorem}\label{thm:anon}
Without identifiers and without knowledge of $n$, every scheme for 2-edge-connectivity has size at least $\log_2\log_2 n-O(1)$ for all large $n$, also if the graphs are promised to be bipartite.
\end{theorem}

\begin{theorem}\label{thm:deg}
For every $D\ge1$ the scheme of Theorem~\ref{thm:ub} has accepted labels of $O(\log(D+1))$ bits on every 2-edge-connected graph of degeneracy at most $D$. The vertices do not know $D$.
\end{theorem}

Table~\ref{tab} compares these bounds with the previous ones, to our knowledge the best. On all graphs the sizes for the two properties are $\Theta(\log n)$ and $O(\log\log n)$. On planar graphs they are $\Theta(\log n)$ and $O(1)$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{3.6cm}@{}}
\toprule
Property & Previous best lower bound & Previous best upper bound & Here\\
\midrule
2-vertex-connectivity, with identifiers & not bounded by a constant~\cite{zen} & $O(\log n)$~\cite{decomp} & $\Omega(\log n)$, so $\Theta(\log n)$\\
2-vertex-connectivity, no identifiers & $\Omega(\log\log^* n)$~\cite{cert} & & $\Omega(\log n)$\\
2-vertex-connectivity, maximum degree $D\ge3$, $n\ge2D+1$ & & $O(2^D D\log D)$~\cite{cert} & $\Omega(\log D)$\\
\addlinespace
2-edge-connectivity, with identifiers & & $O(\log n)$~\cite{decomp} & $O(\log\log n)$\\
2-edge-connectivity, no identifiers & & $O(1)$ for bounded expansion~\cite{cert} & $\Theta(\log\log n)$; $O(\log(D+1))$ for degeneracy $D$\\
\bottomrule
\end{tabular}
\caption{Label sizes in bits.}\label{tab}
\end{table}

\section{Lower bound for 2-vertex-connectivity}

\begin{proof}[Proof of Theorem~\ref{thm:lb}]
\emph{Graphs.} Let $m\ge3$ and take vertices $h,u_1,\dots,u_m,v_1,\dots,v_m$ with fixed identifiers, so $n=2m+1$. For a permutation $\pi$ of $\{1,\dots,m\}$ without fixed points let $G_\pi$ have the edges $u_iv_i$, $hv_i$ and $v_iu_{\pi(i)}$ for all $i$. The graph $G_\pi-h$ is a disjoint union of cycles, one for each cycle of $\pi$, and each of them contains a neighbour of $h$. So $G_\pi$ is connected.
\begin{itemize}
\item If $\pi$ is a single cycle of length $m$, then $G_\pi$ is a cycle together with a vertex that has $m\ge2$ neighbours on it. So $G_\pi$ is 2-vertex-connected.
\item If $\pi$ has at least two cycles, then $h$ is a cut vertex.
\end{itemize}

\emph{Counting.} Suppose there is a scheme of size $b$. We may assume that all labels have exactly $b'=b+1$ bits. For each of the $(m-1)!$ permutations $\pi$ that are a single cycle fix a labelling of $G_\pi$ that is accepted. There are $2^{b'(2m+1)}$ labellings of the $2m+1$ vertices. So there is a set $\mathcal P$ of at least $(m-1)!/2^{b'(2m+1)}$ such permutations with the same labelling $\Lambda$. Let $E=\{(i,\pi(i)):\pi\in\mathcal P,\ 1\le i\le m\}$.

\begin{claim}\label{cl:cycle}
If $\sigma$ is a permutation with $(i,\sigma(i))\in E$ for all $i$, then $\sigma$ is a single cycle.
\end{claim}

To prove the claim, note that no pair $(i,i)$ is in $E$, so $\sigma$ has no fixed points. Label $G_\sigma$ with $\Lambda$. We compare what the vertices see with graphs $G_\pi$, $\pi\in\mathcal P$, which are accepted with $\Lambda$.
\begin{itemize}
\item The vertex $h$ sees $v_1,\dots,v_m$, as in every $G_\pi$.
\item The vertex $v_i$ sees $h$, $u_i$ and $u_{\sigma(i)}$. Choose $\pi\in\mathcal P$ with $\pi(i)=\sigma(i)$. In $G_\pi$ it sees the same.
\item The vertex $u_j$ with $j=\sigma(i)$ sees $v_j$ and $v_i$. In $G_\pi$ with the same $\pi$ it sees the same.
\end{itemize}
So all vertices of $G_\sigma$ accept. Then $G_\sigma$ is 2-vertex-connected, and $\sigma$ is a single cycle. This proves the claim.

All single cycles of length $m$ have the same sign. Let $A$ be the $0/1$ matrix of size $m\times m$ with ones at the positions in $E$. Every nonzero term of the Leibniz formula for $\det A$ comes from a permutation as in the claim, and all these terms have the same sign. So the number of permutations inside $E$ is $\abs{\det A}$. By Hadamard's inequality~\cite{had} this is at most $m^{m/2}$, since every row of $A$ has norm at most $\sqrt m$. All $\pi\in\mathcal P$ are inside $E$, hence
\[\frac{(m-1)!}{2^{b'(2m+1)}}\le m^{m/2}.\]
With $m!\ge(m/e)^m$ this gives $b'(2m+1)\ge\frac m2\log_2 m-O(m)$, so $b\ge\frac14\log_2 m-O(1)$.

\emph{Even $n$.} Replace the edge $u_1v_1$ by a path $u_1yv_1$. The proof is the same with one more label.

\emph{Structure.} Each cycle of $G_\pi-h$ together with $h$ and the edges to $h$ is planar, and these graphs share only $h$. So $G_\pi$ is planar. A cycle has pathwidth $2$, and adding $h$ to all parts of a path decomposition of $G_\pi-h$ gives pathwidth at most $3$.
\end{proof}

\begin{remark}[constant $1/2$]
A strongly connected digraph in which all in-degrees and out-degrees are at least $3$ has a directed cycle of even length~\cite{even}. This improves the count. Let $A$ be a $0/1$ matrix of size $m\times m$ in which all nonzero terms of the determinant have the same sign, and let $c(A)$ be their number. Then $c(A)\le3^m$. To see this by induction, let $c(A)>0$ and permute the columns so that the diagonal is $1$. Let $\Gamma$ be the digraph of the other ones of $A$. It has no directed cycle of even length, since such a cycle and fixed points elsewhere would give a term of the other sign. Entries between different strong components of $\Gamma$ are in no nonzero term and can be set to $0$. So some row or column of $A$ has at most $3$ ones. Expand along it: the minors inherit the sign condition, so $c(A)\le3\cdot3^{m-1}$. With $3^m$ in place of $m^{m/2}$ the lower bound becomes $\frac12\log_2 n-O(1)$.
\end{remark}

\begin{corollary}[bounded degree]\label{cor:deg}
For $D\ge3$ and $n\ge2D+1$, every scheme for 2-vertex-connectivity of $n$-vertex graphs with maximum degree at most $D$ has size at least $\frac14\log_2 D-O(1)$.
\end{corollary}

\begin{proof}
Take $m=D$. Then $h$ has degree $D$ and all other degrees are at most $3$. For $n>2D+1$ replace the edge $u_1v_1$ by a path with the inner vertices $y_1,\dots,y_k$, $k=n-2D-1$. Put two permutations in the same group if their labellings agree on $h$, on all $u_i$ and $v_i$, and on $y_1$ and $y_k$. These are at most $2m+3$ labels. In $G_\sigma$ give $y_2,\dots,y_{k-1}$ the labels from one fixed $\pi_0$ in the group. All vertices then see what they see in an accepted graph, and the count is as before. For bounded $D$ the statement is trivial.
\end{proof}

Theorem~\ref{thm:lb} holds for schemes without identifiers as well, since a verifier can ignore them.

\section{Labels for 2-edge-connectivity without identifiers}\label{sec:ub}

In the \emph{anonymous} model a vertex sees its own label and the multiset of the labels of its neighbours. There are no identifiers, and $n$ is not known. Flows give a simple verifier for this model.

\paragraph{Flow labels.} Let $f$ be a function that maps two labels to an element of an abelian group, with $f(x,y)=-f(y,x)$. Let $\ell(v)$ be the label of $v$. A vertex $v$ accepts if $f(\ell(v),\ell(u))\ne0$ for every neighbour $u$, and the sum of $f(\ell(v),\ell(u))$ over all neighbours $u$ is $0$.

\emph{Soundness.} Suppose that all vertices accept and that $uw$ is a bridge. Let $X$ be the vertex set of the component of $G-uw$ that contains $u$. Add the sums of all vertices in $X$. The edges inside $X$ cancel, and $f(\ell(u),\ell(w))=0$ remains, a contradiction. This holds for arbitrary labels.

It remains to find short labels and one function $f$ for all 2-edge-connected graphs. Let $K=\ceil{C\log^2 n}$ for a large constant $C$, and let $M>K$ be a prime with $M\le2K$. Every label contains $M$, and a vertex rejects if a neighbour has another value. The group is $\Q/2\Z\times\Q/M\Z\times\Z/M\Z$. So there are three flows, and every edge needs a nonzero value in one of them. Each flow has its own part of the label, and $f$ is $0$ on pairs of labels that do not fit the description below or that in Section~\ref{sec:deg}. The kind of each sending rule is part of the label, so one function $f$ serves both theorems.

Choose a root $r$ and let $d(v)$ be the distance to $r$. The \emph{lower neighbours} of $v$ are its neighbours at distance $d(v)-1$. The label of $v$ has $d(v)\bmod3$, so an edge shows which end is lower, and one bit that tells whether $v$ has exactly one lower neighbour. There are three kinds of edges: edges inside a layer, edges from a vertex to its only lower neighbour, called \emph{single} edges, and the other edges between layers. Each flow is built from the last layer to the first, and the labels that the vertices of a layer have as receivers are chosen when the next layer sends. A vertex $v\ne r$ receives values from the next layer and sends values to its lower neighbours such that its sum is $0$. At the root the sum is then $0$ as well, since the sums of all vertices add up to $0$.

\paragraph{Flow 1, nonzero inside layers.} The value is $1$ on all edges inside a layer. This is allowed, since $1=-1$ in $\Q/2\Z$. So $v$ has to send an integer with a given parity. The vertices that need an odd integer do so with the sharing lemma of~\cite[Lemma~10]{parity}: they send odd integers in total, every vertex receives an integer, the values depend only on the labels of the two ends, and the labels have $O(\log\log n)$ bits. The other vertices send $0$.

\paragraph{Flow 2, nonzero on the edges between layers that are not single.} The value is $0$ inside layers. We use the following lemma for each layer $S$ with at least one vertex, where $R$ is the set of lower neighbours of $S$.

\begin{lemma}\label{lem:share}
Let $B$ be a bipartite graph with sides $S$ and $R$ and at most $n$ vertices, in which every $s\in S$ has degree $d_s\ge1$, and let integers $\tau_s$ be given. There are labels with $O(\log\log n)$ bits for all vertices and values $x_s(r)\in\Q/M\Z$ for the edges $sr$ that depend only on the labels of $s$ and $r$ and on $M$, such that the values of the edges at $s$ have the sum $\tau_s$, every $r$ receives an integer in total, and $x_s(r)\ne0$ whenever $d_s\ge2$.
\end{lemma}

\begin{proof}
A vertex $s$ with $d_s=1$ sends $\tau_s$. The other vertices are called small if $d_s\le K$ and large if $d_s>K$.

\emph{Small vertices.} Consider numbers $q_s\in\Q/\Z$ for the small $s$ with $d_sq_s=0$ for all $s$ and with the sum $0$ over the small neighbours $s$ of $r$, for all $r\in R$. Take such a choice with as many $q_s\ne0$ as possible.

If $q_s\ne0$, then $s$ sends the same value $q_s+k$ on all its edges, with an integer $k$ such that $d_s(q_s+k)=\tau_s$ modulo $M$. Such a $k$ exists since $d_sq_s$ is an integer and $d_s<M$ is invertible modulo $M$. The value is not an integer, so it is not $0$.

Let $E$ be the set of small $s$ with $q_s=0$. For $T\subseteq E$ let $N(T)$ be the set of its neighbours. We claim $\abs T\le2K\abs{N(T)}$. Assume the contrary and consider all choices of $q'_s\in\Q/\Z$ for $s\in T$ with $d_sq'_s=0$. There are at least $2^{\abs T}$ of them, since $d_s\ge2$. The sums at the vertices of $N(T)$ are multiples of $1/\Lambda$, where $\Lambda\le4^K$ is the least common multiple of $1,\dots,K$. So there are at most $4^{K\abs{N(T)}}<2^{\abs T}$ different outcomes, and two choices have the same sums. Their difference is not $0$ and has the sum $0$ at every vertex. Adding it to $q$ changes no $q_s$ outside $T$ and makes some $q_s$ with $s\in T$ nonzero. This contradicts the choice of $q$.

By the claim and Hall's theorem every $s\in E$ can be assigned a neighbour $\rho(s)$ such that no vertex is used more than $2K$ times. Let $J$ be the graph on $R$ in which $\rho(s)$ is joined to all other neighbours of $s$, for all $s\in E$. Every set $X\subseteq R$ spans at most $2K^2\abs X$ edges of $J$, so $J$ has a proper colouring with $4K^2+1$ colours. Then $\rho(s)$ has a colour that no other neighbour of $s$ has. The label of $s$ names this colour and two integers $a,c\ne0$ modulo $M$ with $c+(d_s-1)a=\tau_s$. They exist since $d_s-1$ is invertible modulo $M$ and $M\ge3$. Then $s$ sends $c$ to $\rho(s)$ and $a$ to its other neighbours.

\emph{Large vertices.} Put $t=\ceil{C'\ln n}$. Every $r\in R$ gets a random part from $\{1,\dots,t\}$ and a random level, where level $i\ge1$ has probability $2^{-i}$. All levels above $2+\log_2 n$ are replaced by one common value that is not used below. Let $s$ be large. By the Chernoff bound all parts contain between $d_s/(2t)$ and $2d_s/t$ neighbours of $s$, with probability at least $1-1/(4n)$. Take $i\ge1$ with $1\le(d_s/t)2^{-i}<2$. In each part the number of neighbours of $s$ with level $i$ is binomial with mean between $1/2$ and $4$ and success probability at most $1/2$, so it is $1$ with at least constant probability. The parts are independent. So for suitable $C$ and $C'$, with positive probability every large $s$ has two pairs of a part and the level $i$ that each occur at exactly one neighbour. The label of $s$ names these two pairs and two integers $c_1,c_2\ne0$ modulo $M$ with $c_1+c_2+(d_s-2)=\tau_s$, and $s$ sends $c_1$ and $c_2$ to these two neighbours and $1$ to the others. Such $c_1,c_2$ exist since $M\ge3$.

All integers in the labels are at most polylogarithmic in $n$, and every $q_s$ is a fraction with denominator at most $K$.
\end{proof}

\paragraph{Flow 3, nonzero on single edges.} Remove all single edges from $G$ and contract every component of the rest to one vertex. The result is a 2-edge-connected multigraph, possibly with loops, whose edges are the single edges. It has a nowhere-zero flow with values in $\Z/M\Z$, since $M\ge8$~\cite{flows}. Every vertex with exactly one lower neighbour stores the value of its single edge. Then in every component of the rest the sum of the amounts that its vertices still have to send is $0$. In every component choose a root, and let the vertices send these amounts along the distance layers of the component, whose numbers modulo $3$ are also stored. A vertex with at most $K$ neighbours in the next lower layer divides its amount by this number modulo $M$ and sends the same value to all of them. The other vertices send all to one neighbour, which they name by a part and a level as above.

Every edge has a nonzero value in one of the flows, and all labels have $O(\log\log n)$ bits. This proves Theorem~\ref{thm:ub}.\qed

\section{Bounded degeneracy}\label{sec:deg}

\begin{proof}[Proof of Theorem~\ref{thm:deg}]
Let $G$ be $D$-degenerate, so every subgraph with $m$ vertices has at most $Dm$ edges. Use the three flows of Section~\ref{sec:ub} with $K=\max(3D,8)$ and a prime $M$ with $K<M\le2K$, and change the treatment of the vertices $s$ with $d_s>K$.

\emph{Flow 1.} The sharing lemma has a version with labels of $O(\log(D+1))$ bits for $D$-degenerate graphs~\cite[Lemma~12]{parity}.

\emph{Flow 2.} Small vertices are treated as in Lemma~\ref{lem:share}. Let $T$ be a set of large vertices. The subgraph of $B$ on $T$ and its neighbours $N(T)$ has more than $3D\abs T$ edges and at most $D(\abs T+\abs{N(T)})$, so $\abs{N(T)}\ge2\abs T$. By Hall's theorem every large $s$ can be assigned two neighbours $\rho_1(s)$ and $\rho_2(s)$, such that all these vertices are different. Let $J$ be the graph on $R$ in which $\rho(s)$ for $s\in E$, and $\rho_1(s)$ and $\rho_2(s)$ for large $s$, are joined to all other neighbours of $s$. Let $X\subseteq R$, and let $T$ be the set of the vertices $s$ with one of these neighbours in $X$. Then $\abs T\le(2K+1)\abs X$. An edge of $B$ between $T$ and $X$ gives at most two edges of $J$ inside $X$, so there are at most $2D(\abs T+\abs X)\le4D(K+1)\abs X$ of them. So $J$ has a proper colouring with $O(D^2)$ colours. A large $s$ names the colours of $\rho_1(s)$ and $\rho_2(s)$ and sends $c_1$ and $c_2$ to them and $1$ to its other neighbours, as in Lemma~\ref{lem:share}.

\emph{Flow 3.} The graph without the single edges is $D$-degenerate as well. Take one layer of its components as senders. A sender with at most $K$ neighbours in the next lower layer sends the same value to all of them. Any other sender $s$ sends all to one neighbour $\rho(s)$. As in flow 2, Hall's theorem gives such neighbours that are all different. Join $\rho(s)$ to all other neighbours of $s$ in the next lower layer, for all these $s$. For a set $X$ of receivers at most $\abs X$ vertices $s$ have $\rho(s)\in X$, so $X$ spans at most $2D\abs X$ of these new edges. So the new graph has a proper colouring with $O(D)$ colours. This is a further colour in the labels, and $s$ names the colour of $\rho(s)$.

All integers in the labels are polynomial in $D$, so the labels have $O(\log(D+1))$ bits.
\end{proof}

\section{Lower bound without identifiers}

\begin{proof}[Proof of Theorem~\ref{thm:anon}]
Let $N\ge3$. The graph $G_N$ has \emph{points} $p_1,\dots,p_N$ and for all $1\le a<b\le N+1$ with $b-a\ge2$ an \emph{interval vertex} $[a,b)$ that is adjacent to $p_a,\dots,p_{b-1}$. It is bipartite, has $N+N(N-1)/2$ vertices, and is 2-edge-connected. For other values of $n$, take the largest $N$ for which $G_N$ has at most $n$ vertices, and add copies of the vertex $[1,3)$ with the same neighbours.

Let a labelling of $G_N$ be given that all vertices accept, and let $r$ be the number of different labels of interval vertices. For a label $x$ let $\Gamma_x$ be the graph on $\{1,\dots,N+1\}$ that has the edge $ab$ for every interval vertex $[a,b)$ with label $x$.

\begin{claim}\label{cl:comp}
For every label $x$ and every $b\le N$, the numbers $b$ and $b+1$ are in different components of $\Gamma_x$.
\end{claim}

Otherwise $\Gamma_x$ has a path from $b$ to $b+1$. Let $A$ be the set of its intervals that are passed from left to right, and $B$ the set of those passed from right to left. Every point other than $p_b$ is in as many intervals of $A$ as of $B$, and $p_b$ is in one more interval of $A$. Take two copies $G'$ and $G''$ of the graph, with the same labels. In $G'$ delete the interval vertices in $B$, and for every vertex in $A$ add a new vertex with the same label and the same neighbours. In $G''$ do the same with $A$ and $B$ exchanged. Now every point has as many neighbours with label $x$ as before, except that the copy $p'$ of $p_b$ in $G'$ has one more and the copy $p''$ of $p_b$ in $G''$ has one fewer. Some interval in $A$ contains $p_b$. Let $w$ be its new vertex in $G'$. Replace the edge $wp'$ by $wp''$. Then every vertex sees what some vertex of $G_N$ sees, so all vertices accept. But $wp''$ is the only edge between the two parts, so it is a bridge. The component that contains it is a connected graph with a bridge that is accepted, a contradiction. This proves Claim~\ref{cl:comp}.

\begin{claim}
$r\ge\frac12\log_2N$.
\end{claim}

Two numbers $a,b\in\{1,\dots,N+1\}$ with $b-a\ge2$ are in the same component of $\Gamma_x$, where $x$ is the label of $[a,b)$. For every label $x$ give each component of $\Gamma_x$ an independent random bit. Let $Z$ be the set of all $a\le N$ such that for every $x$ the component of $a$ in $\Gamma_x$ has bit $0$ and the component of $a+1$ has bit $1$. By Claim~\ref{cl:comp}, $a$ is in $Z$ with probability $4^{-r}$. Suppose that $a<a'$ are both in $Z$. Then $a$ and $a'+1$ are in the same component of some $\Gamma_x$, whose bit is $0$ because of $a$ and $1$ because of $a'$, a contradiction. So $\abs Z\le1$, and $N\cdot4^{-r}\le1$. This proves the claim.

Since $N\ge\sqrt n$ for large $n$, some interval vertex has a label of at least $\log_2\log_2n-O(1)$ bits. The added copies do not change the argument, and the new graph is bipartite.
\end{proof}

\section{Lean formalization}\label{sec:lean}

The lower bound of Theorem~\ref{thm:lb} for connected graphs is formalized in Lean~4 (\path{leanprover/lean4:v4.36.0-rc1}) with Mathlib at revision \texttt{d875a8de5222}. The source is the file \path{TwoConnCert/LowerBound.lean} in the folder \path{laif/local-certification-2-connectivity/lean} of \url{https://github.com/ssenge/LAIF}. It uses Mathlib only, without further assumptions.
\begin{itemize}
\item \texttt{label\_bound}: if labels of at most $b$ bits certify 2-vertex-connectivity of all connected graphs on $n$ vertices with identifiers from a set of exactly $n$ elements, then $b\ge\frac14\log_2n-4$. This holds for every $n$, and the verifier may depend on $n$.
\item \texttt{factorial\_le}: the counting bound $(m-1)!\le\abs{L}^n m^{m/2}$ for $n\ge2m+1$ and a label set $L$. In place of the longer path for even $n$, extra vertices joined to $u_1$ and $v_1$ are used.
\item \texttt{card\_sq\_le}: the sign and determinant step for permutations inside a $0/1$ pattern.
\item \texttt{exists\_certifies}: for every $n$ there is a verifier with a finite label set that certifies 2-vertex-connectivity, so the assumption of \texttt{label\_bound} can be met.
\end{itemize}
The theorems depend only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Planarity and pathwidth of the graphs, the remark on the constant $1/2$, Corollary~\ref{cor:deg}, Theorems~\ref{thm:ub}, \ref{thm:anon} and~\ref{thm:deg}, and the $O(\log n)$ upper bound of~\cite{decomp} are not part of the formalization.

The same folder has scripts that test the constructions on small graphs: the graphs $G_\pi$ for $m\le6$, the labels of Sections~\ref{sec:ub} and~\ref{sec:deg}, and the construction of Claim~\ref{cl:comp} for $N\le9$.

\section{Limits}

\begin{itemize}
\item The constant $1/2$ in the remark after Theorem~\ref{thm:lb} need not be best possible.
\item Theorem~\ref{thm:anon} is for the model without identifiers. With identifiers no lower bound that grows with $n$ is given for 2-edge-connectivity.
\item For maximum degree $D$ there remains a gap between $\Omega(\log D)$ and the upper bound of~\cite{cert} for 2-vertex-connectivity.
\item Graphs are promised to be connected, as in the usual model where the graph is the network.
\end{itemize}

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the formalization and the check scripts, and to draft the text.


\begin{thebibliography}{9}\small\raggedright

\bibitem{cert} Y.-J.~Chang, Y.-X.~Lee, M.-T.~Tsai. Local Certification of Vertex and Edge Connectivity. \href{https://arxiv.org/abs/2607.13677}{arXiv:2607.13677}, 2026.

\bibitem{zen} Boundless Research Team. Superconstant Lower Bound for Local Certification of Two-Vertex-Connectivity with Unique Identifiers. Zenodo, 2026. \href{https://doi.org/10.5281/zenodo.25672971}{doi:10.5281/zenodo.25672971}.

\bibitem{decomp} N.~Bousquet, L.~Feuilloley, T.~Pierron. Local certification of graph decompositions and applications to minor-free classes. \emph{Journal of Parallel and Distributed Computing} 193, 2024, 104954.

\bibitem{had} J.~Hadamard. R\'esolution d'une question relative aux d\'eterminants. \emph{Bulletin des Sciences Math\'ematiques} 17, 1893.

\bibitem{flows} F.~Jaeger. Flows and generalized coloring theorems in graphs. \emph{Journal of Combinatorial Theory, Series B} 26(2), 1979, 205-216.

\bibitem{parity} P.~Montealegre, J.~Valenzuela. Tight Bounds for Anonymous Parity Certification. \href{https://arxiv.org/abs/2610.38829}{arXiv:2610.38829}, 2026.

\bibitem{even} C.~Thomassen. The even cycle problem for directed graphs. \emph{Journal of the American Mathematical Society} 5(2), 1992, 217-229.

\end{thebibliography}
\end{document}